\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Capped delegation of votes is better for the majority than free delegation}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\file}[1]{\texttt{#1}}

\title[Capped delegation of votes]{Capped delegation of votes is better for the majority than free delegation}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In a vote between two alternatives, $m$ people hand their votes over to the voters, each to a voter chosen at random.
Every voter favors alternative $A$ with probability $p>1/2$, independently, and the number of voters may be random. Under
free delegation a voter can collect any number of votes. Under capped delegation a voter who has $c$ votes
gets no more, and further votes go to the others. Gersbach, Mamageishvili and Schneider showed that both rules lower the
probability that $A$ wins, and conjectured in 2021 that with a cap it is never smaller than without one. We prove this for
all $m$ and $c$ and every distribution of the number of voters. The inequality holds already for fixed numbers $k>l$ of
voters on the two sides, and we determine when it is strict. The proof passes from one rule to the other one vote at a time
and replaces the votes by independent Poisson processes. What remains is that in a nearly tied vote the voters of the
smaller side are more likely to have reached the cap. This follows from the likelihood ratio order and a comparison of
binomial coefficients. The formulas used so far to compute the effect of a cap belong to simplified rules, for which the
inequality is immediate. Whether a smaller cap is always at least as good for the majority remains open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Three rules}

Some voters decide between two alternatives $A$ and $B$ by majority. Every voter favors $A$ with probability $p$ and $B$ with
probability $1-p$, independently of the others. We speak of $A$-voters and $B$-voters. The number of voters may be random: it
is $i$ with probability $F(i)$, where $F$ can be any probability distribution on $\{0,1,2,\dots\}$. There are also $m\ge1$
delegators, who have one vote each but do not want to vote. Gersbach, Mamageishvili and Schneider \cite{GMS} compare three
rules for their votes.

Under \emph{conventional voting} the delegators abstain, and every voter has one vote. Under \emph{free delegation} every
delegator hands the vote over to a voter. The delegators do not know what the voters favor, so this voter is chosen uniformly
at random, independently of the other choices. Under \emph{capped delegation} no voter may have more than $c$ votes, their own
vote included. Here $c\ge1$ is a given number, the cap. The delegated votes are handed over one after the other. For each of
them voters are drawn uniformly at random until one comes up who has fewer than $c$ votes, and this voter gets the vote. When
all voters have $c$ votes, the remaining delegated votes are lost.

In the end all voters cast all the votes they have, and the alternative with more votes wins. A tie, which includes the case
$i=0$, is decided by a fair coin. Let $P(p)$, $P(p,m)$ and $P_c(p,m)$ be the probabilities that $A$ wins under the three rules.
For fixed numbers $k$ of $A$-voters and $l$ of $B$-voters we write $G(k,l,m)$ and $G_c(k,l,m)$ for the probabilities that $A$
wins under free and under capped delegation. Thus
\begin{equation}\label{eq:P}
  P_c(p,m)=\sum_{i=0}^\infty F(i)\sum_{k=0}^i\binom ik p^k(1-p)^{i-k}\,G_c(k,i-k,m),
\end{equation}
and without the index $c$ this is a formula for $P(p,m)$. Under free delegation the number $h$ of delegated votes that go to
$A$-voters has a binomial distribution, so that for $k+l\ge1$
\begin{equation}\label{eq:G}
  G(k,l,m)=\sum_{h=0}^m\binom mh\Bigl(\frac k{k+l}\Bigr)^h\Bigl(\frac l{k+l}\Bigr)^{m-h}g(k+h,l+m-h),
\end{equation}
where $g(a,b)$ is $1$, $\frac12$ or $0$ for $a>b$, $a=b$ or $a<b$. For $G_c$ we do not have such a formula, because the chance that
a vote goes to an $A$-voter depends on how many voters on either side have reached the cap.

\subsection{An example}

Let there be two $A$-voters and one $B$-voter. For $m=2$ and free delegation, $B$ wins only if both votes go to the $B$-voter.
This has probability $\frac19$, so $G(2,1,2)=\frac89$. With the cap $c=2$ the two votes go to two different voters. Then the
$A$-voters have at least three of the five votes, and $G_2(2,1,2)=1$. Table~\ref{tab:three} lists more values.

\begin{table}[ht]
\centering
\begin{tabular}{lccccccc}
\toprule
$m$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
free & $5/6$ & $8/9$ & $23/27$ & $8/9$ & $212/243$ & $656/729$ & $1948/2187$\\
$c=5$ & $5/6$ & $8/9$ & $23/27$ & $8/9$ & $212/243$ & $656/729$ & $3995/4374$\\
$c=4$ & $5/6$ & $8/9$ & $23/27$ & $8/9$ & $145/162$ & $1$ & $1$\\
$c=3$ & $5/6$ & $8/9$ & $47/54$ & $1$ & $1$ & $1$ & $1$\\
$c=2$ & $5/6$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\caption{The probabilities $G(2,1,m)$ and $G_c(2,1,m)$ that two $A$-voters win against one $B$-voter.}
\label{tab:three}
\end{table}

In every column the numbers grow from top to bottom or stay the same. A cap $c>m$ has no influence, because no voter can get
more than $m+1$ votes. The entry for $m=c=4$ shows that a cap $c\le m$ can be without influence on the result too: a voter who
has reached four of the seven votes wins in any case.

\subsection{The conjecture}

In \cite{GMS} it is shown that for $p>\frac12$ delegation lowers the probability that $A$ wins, both without a cap and with a
cap $c>1$ \cite[Theorems 1 and 2]{GMS}, apart from degenerate cases such as a single voter. So delegation helps the alternative
that is less likely to win. The authors expect that a cap makes the harm for the majority smaller.

\begin{conjecture}[Gersbach, Mamageishvili and Schneider {\cite[Conjecture 1]{GMS}}]\label{conj:GMS}
$P(p,m)\leq P_c(p,m)$ for any $m\geq1$, $c\geq1$ and $p>0.5$.
\end{conjecture}

They note that both sides are equal for $c>m$, and for $m=1$ and $c>1$, and that $P_1(p,m)=P(p)$, so that the case $c=1$ is known.
The first two versions of the preprint \cite{GMS} state the inequality as a theorem. It is a conjecture in the third version and
in the thesis of Schneider \cite[Conjecture 3.1]{Schneider}, where Chapter 3 is a later version of the same text. A version
without proofs appeared as \cite{GMSmarble}. The later paper \cite{GSS} studies voters with different weights.

In this paper $P_c$ always belongs to the rule that we have described, which \cite{GMS} explains in words and in Algorithm 1. The
formulas and the numerical values for $P_c$ in \cite{GMS} and \cite{Schneider} belong to simplified rules, which limit only the
total number of votes of each side and not the number of votes of a single voter. For these rules the inequality is immediate, see
Section~\ref{sec:simple}.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $k>l\ge0$, $m\ge1$ and $c\ge1$ be integers. Then $G_c(k,l,m)\ge G(k,l,m)$. The inequality is strict if and only if
\begin{equation}\label{eq:strict}
  l\ge1,\qquad m\ge c,\qquad m\ge k-l\qquad\text{and}\qquad m+k-l\ge2(c-1).
\end{equation}
\end{theorem}

So a cap never harms the larger side. This implies the conjecture.

\begin{corollary}\label{cor:random}
Let $m,c\ge1$ and $\frac12\le p\le1$. Then $P(p,m)\le P_c(p,m)$ for every distribution $F$ of the number of voters. In
particular, Conjecture~\ref{conj:GMS} is true. If $\frac12<p<1$ and $F(i)>0$ for some odd $i\ge m+2$, then the inequality is
strict if and only if $c\le m$.
\end{corollary}

The condition on $F$ holds for every Poisson distribution, for example. Together with \cite[Propositions 2 and 3]{GMS} the
corollary also proves two statements that are derived from the conjecture in \cite[Section 4.3]{GMS}: for $p>\frac12$ and a fixed
$c$, $P_c(p,m)$ tends to $1$ if the number of voters has a Poisson distribution whose mean tends to infinity, even if $m$ depends on
the mean, and for a fixed $F$ it tends to $P(p)$ if $m$ tends to infinity.

\subsection{The idea of the proof}

Fix $k$ $A$-voters and $l<k$ $B$-voters, and pass from free to capped delegation one vote at a time: let the first $t$ votes
obey the cap, let the others be free, and compare $t$ with $t+1$. Only one vote is treated differently, and it matters only if
the numbers of the other votes of the two sides are equal or differ by one. The cap takes this vote away from the voters who are
full, that is, who have $c$ votes already. This is good for the side that has fewer full voters in proportion to its size. If
the two sides have almost the same number of votes, then the voters of the smaller side have more votes on the average, and one
expects that a larger part of them is full. What has to be proved is that this is true on the average over all $t$. For this
purpose we let the votes arrive at the times of independent Poisson processes, one for every voter. Then the voters become
independent, and we can fix the number of full voters. What is left is an inequality for sums of independent random variables. It
follows from the likelihood ratio order (Lemma~\ref{lem:compare}) and an inequality between binomial coefficients
(Lemma~\ref{lem:weights}).

\section{Random numbers of voters, and simplified rules}\label{sec:simple}

\subsection{From fixed to random numbers of voters}

We derive Corollary~\ref{cor:random} from Theorem~\ref{thm:main}. If the names of the two alternatives are exchanged, the rules
stay the same. So $G(l,k,m)=1-G(k,l,m)$ and $G_c(l,k,m)=1-G_c(k,l,m)$, and for $k=l$ all these probabilities are $\frac12$. With
$\Delta(k,l)=G_c(k,l,m)-G(k,l,m)$ we get from \eqref{eq:P}
\begin{equation}\label{eq:sym}
  P_c(p,m)-P(p,m)=\sum_{i=0}^\infty F(i)\sum_{k>i/2}\binom ik\bigl(p^k(1-p)^{i-k}-p^{i-k}(1-p)^k\bigr)\,\Delta(k,i-k).
\end{equation}
For $p\ge\frac12$ and $k>i/2$ the difference in parentheses is not negative, and $\Delta(k,i-k)\ge0$ by Theorem~\ref{thm:main}.
This proves the inequality.

Let $\frac12<p<1$. Then the difference in parentheses is positive. If $c>m$, then no voter has $c$ votes before the last vote is
handed over, so both rules are the same. Let $c\le m$, and let $i\ge m+2$ be odd with $F(i)>0$. Let $d$ be the odd one of the
numbers $m$ and $m-1$, and put $k=(i+d)/2$ and $l=(i-d)/2$. Then $l\ge1$, $k-l=d\le m$ and $m+d\ge2m-1>2(c-1)$. So
\eqref{eq:strict} holds, and the summand for $i$ and $k$ in \eqref{eq:sym} is positive. This completes the proof of the corollary.

The inequality holds for every joint distribution of the numbers of $A$-voters and $B$-voters for which $k$ $A$-voters and $l$
$B$-voters are at least as likely as $l$ $A$-voters and $k$ $B$-voters, for all $k>l$. Nothing else was used.

\subsection{Two simplified rules}

For computations the sources use simpler rules in place of the rule with the cap. Let $h$ be the number of delegated votes that
go to the $A$-voters under free delegation, and let $a=k+h$ and $b=l+m-h$ be the total numbers of votes of the two sides. Under
the cap they cannot be larger than $ck$ and $cl$. The first simplified rule, in \cite[Section 3]{GMS}, replaces them by
$a'=\min\{a,ck\}$ and $b'=\min\{b,cl\}$. The second one, in \cite[Section 3.3]{Schneider}, gives the votes of one side above its
limit to the other side, up to the limit of that side:
\begin{align*}
  a'&=ck,&b'&=\min\{a+b-ck,cl\}&&\text{if $a>ck$,}\\
  a'&=\min\{a+b-cl,ck\},&b'&=cl&&\text{if $a\le ck$ and $b>cl$,}
\end{align*}
and otherwise nothing is changed. In both cases $h$ keeps its binomial distribution, and the probability that $A$ wins is given by
\eqref{eq:G} with $g(a',b')$ in place of $g(a,b)$.

These rules treat the voters of one side as a group, which is called a simplification in \cite{Schneider}, and their results
differ from those of the rule itself. For $k=2$, $l=1$ and $m=c=2$ the first one gives $\frac{17}{18}$ in place of
$G_2(2,1,2)=1$. Table~\ref{tab:poisson} shows the example of \cite[Table 1]{GMS}, with a new column for the rule itself. There
the cap has a much larger effect than the simplified rule suggests: for $m=10$ it makes up for about one half of the loss of $A$.

\begin{table}[ht]
\centering
\begin{tabular}{rcccc}
\toprule
 & conventional & free & simplified, $c=2$ & capped, $c=2$\\
$m$ & $P(p)$ & $P(p,m)$ & \cite[Table 1]{GMS} & $P_2(p,m)$\\
\midrule
$1$ & $0.814130$ & $0.808443$ & $0.808443$ & $0.808443$\\
$2$ & $0.814130$ & $0.804256$ & $0.804256$ & $0.804939$\\
$5$ & $0.814130$ & $0.796578$ & $0.796616$ & $0.800739$\\
$10$ & $0.814130$ & $0.791246$ & $0.792627$ & $0.802845$\\
$300$ & $0.814130$ & $0.808516$ & $0.814130$ & $0.814130$\\
\bottomrule
\end{tabular}
\caption{A Poisson number of voters with mean $20$, and $p=0.6$. All numbers are rounded.}
\label{tab:poisson}
\end{table}

\begin{proposition}\label{prop:simple}
Let $k>l\ge0$ and $m,c\ge1$. Under both simplified rules $A$ wins with at least the probability $G(k,l,m)$. Therefore the
inequality of Conjecture~\ref{conj:GMS} is true for these rules too.
\end{proposition}

\begin{proof}
We show that $g(a',b')\ge g(a,b)$ for every single value of $h$. This is clear if $a<b$, because then $g(a,b)=0$. Let $a\ge b$.
Under the first rule $ck>cl$ gives $a'=\min\{a,ck\}\ge\min\{b,cl\}=b'$, and $a'>b'$ if $a>b$. Under the second rule we have
$a'=ck>cl\ge b'$ if $a>ck$. If $a\le ck$ and $b>cl$, then $a+b-cl>a\ge b>cl$ and $ck>cl$, so that $a'>cl=b'$. Otherwise nothing is
changed. The second statement follows as in the proof of the corollary, because the simplified rules, too, treat the two sides in
the same way.
\end{proof}

\section{Log-concave variables and the likelihood ratio order}\label{sec:lr}

All random variables in this section have integer values. By a value of a random variable we mean a number that it takes with
positive probability. A random variable $C$ is called \emph{log-concave} if
\begin{equation}\label{eq:lc}
  \PP(C=a-d)\,\PP(C=b+d)\le\PP(C=a)\,\PP(C=b)\qquad\text{for all integers $a\le b$ and $d\ge0$.}
\end{equation}
This is true for constants. It is also true if $\PP(C=j)$ is proportional to $\theta^j/j!$ on an interval $J$ of nonnegative
integers and $0$ outside $J$, for some $\theta>0$: if $a-d$ and $b+d$ are in $J$, then so are $a$ and $b$, and
$(a-d)!\,(b+d)!\ge a!\,b!$. In particular, Poisson variables are log-concave.

For random variables $X$ and $Y$ we write $X\preceq Y$ if
\begin{equation}\label{eq:lr}
  \PP(X=a)\,\PP(Y=b)\le\PP(X=b)\,\PP(Y=a)\qquad\text{for all integers $a\ge b$.}
\end{equation}
This is the \emph{likelihood ratio order}. It depends only on the distributions of $X$ and $Y$. The following facts are well
known, see \cite{Karlin} and \cite[Section 1.C]{SS}. We include short proofs.

\begin{lemma}\label{lem:lr}
\begin{enumerate}
\item[(a)] Let $C$ be log-concave and independent of $X$ and of $Y$. If $X\preceq Y$, then $C+X\preceq C+Y$.
\item[(b)] The sum of two independent log-concave variables is log-concave.
\item[(c)] If $x\le y$ for every value $x$ of $X$ and every value $y$ of $Y$, then $X\preceq Y$. In particular, $C\preceq C+V$ if
$C$ is log-concave, $V\ge0$, and $C$ and $V$ are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $c_j=\PP(C=j)$, $x_j=\PP(X=j)$ and $y_j=\PP(Y=j)$, let $a\ge b$, and let
$\kappa(j,n)=c_{b-j}c_{a-n}-c_{a-j}c_{b-n}$. Then $\kappa(n,j)=-\kappa(j,n)$, and therefore
\begin{align*}
  \PP(C+X=b)\,\PP(C+Y=a)&-\PP(C+X=a)\,\PP(C+Y=b)\\
  &=\sum_{j,n}x_jy_n\,\kappa(j,n)=\sum_{j<n}(x_jy_n-x_ny_j)\,\kappa(j,n).
\end{align*}
Let $j<n$. Then $x_ny_j\le x_jy_n$ by \eqref{eq:lr}. Among the four indices in $\kappa(j,n)$ the smallest one is $b-n$ and the
largest one is $a-j$, and $(b-n)+(a-j)=(b-j)+(a-n)$. So $\kappa(j,n)\ge0$ by \eqref{eq:lc}.

(b) For $d=1$ condition \eqref{eq:lc} says that $C\preceq C+1$, and the case $d=1$ implies \eqref{eq:lc} for all $d$ by
induction. So $C$ is log-concave if and only if $C\preceq C+1$. If $C'$ is log-concave too and independent of $C$, then
$C'\preceq C'+1$, and (a) gives $C+C'\preceq C+C'+1$.

(c) Let $a\ge b$. The left side of \eqref{eq:lr} is $0$ unless $a$ is a value of $X$ and $b$ is a value of $Y$. In this case
$a\le b$ by assumption, so $a=b$, and both sides are equal. The last statement follows from (a), since $0\preceq V$.
\end{proof}

To deal with votes that are nearly tied, let $\gamma(0)=1$, $\gamma(1)=\gamma(-1)=\frac12$, and $\gamma(n)=0$ for all other
integers $n$. For independent random variables $X$ and $Y$ and an integer $N$ let
\[
  \Gamma_N(X,Y)=\sum_{a+b=N}\gamma(a-b)\,\PP(X=a)\,\PP(Y=b).
\]
This is $\PP(X=h)\,\PP(Y=h)$ if $N=2h$, and $\frac12\bigl(\PP(X=h)\,\PP(Y=h+1)+\PP(X=h+1)\,\PP(Y=h)\bigr)$ if $N=2h+1$.

\begin{lemma}\label{lem:exchange}
Let $X$, $Y$ and $U$ be independent, let $X\preceq Y$, and let $M$ be an integer that is larger than every value of $U$. Then
$\Gamma_N(X+U,Y+M)\le\Gamma_N(X+M,Y+U)$ for all $N$.
\end{lemma}

\begin{proof}
Both sides are averages over the values of $U$, so we can assume that $U$ is a constant. Let $e=M-U\ge1$ and $a=h-M$, where
$N=2h$ or $N=2h+1$. For $N=2h$ the claim is $\PP(X=a+e)\,\PP(Y=a)\le\PP(X=a)\,\PP(Y=a+e)$, a case of \eqref{eq:lr}. For $N=2h+1$ it
is
\begin{align*}
  \PP(X=a+e)\,\PP(Y=a+1)&+\PP(X=a+e+1)\,\PP(Y=a)\\
  &\le\PP(X=a)\,\PP(Y=a+e+1)+\PP(X=a+1)\,\PP(Y=a+e).
\end{align*}
By \eqref{eq:lr} the first product on the left is at most the second one on the right, since $a+e\ge a+1$, and the second one on
the left is at most the first one on the right.
\end{proof}

\section{One vote at a time}\label{sec:onevote}

In Sections~\ref{sec:onevote} to~\ref{sec:full} and in Proposition~\ref{prop:positive} let $k>l\ge1$ and $c\ge2$, put $i=k+l$, and
let $1\le m<i(c-1)$, so that no vote is lost. We come to the other cases, which are easy, at the end. Let $S$ be the set of the $k$
$A$-voters and $T$ the set of the $l$ $B$-voters. A voter who has $c$ votes is called \emph{full}. A state $x$ gives for every voter
$v$ the number $x_v\ge0$ of delegated votes that $v$ has received, and $|x|=\sum_vx_v$.

For $0\le t\le m$ let $H_t$ be the probability that $B$ wins if the first $t$ delegated votes are handed over by the rule with the
cap $c$ and the other $m-t$ votes by the rule of free delegation. So $H_0=1-G(k,l,m)$, $H_m=1-G_c(k,l,m)$, and
\begin{equation}\label{eq:telescope}
  G_c(k,l,m)-G(k,l,m)=\sum_{t=0}^{m-1}(H_t-H_{t+1}).
\end{equation}
The procedures for $t$ and for $t+1$ differ only in the vote number $t+1$. Let $x$ be the state after the first $t$ votes, let
$f_S$ and $f_T$ be the numbers of full voters in $S$ and in $T$, and let $f=f_S+f_T$. Then $f<i$, because $t<i(c-1)$. Vote number
$t+1$ goes to $T$ with probability $l/i$ if it is free, and with probability $(l-f_T)/(i-f)$ if it obeys the cap. The difference is
\[
  \frac li-\frac{l-f_T}{i-f}=\frac{if_T-lf}{i(i-f)}=\frac{kf_T-lf_S}{i(i-f)}.
\]
The votes after this one are free in both procedures, so they do not depend on its receiver. Let $D$ be the number of votes of $S$
minus the number of votes of $T$ in the end, where vote number $t+1$ is not counted. If this vote goes to $T$, the final difference
is $D-1$, and otherwise it is $D+1$. Since $B$ wins with probability $1$, $\frac12$ or $0$ if the final difference is negative, zero
or positive, this probability is larger by $\gamma(D)$ in the first case. Hence
\begin{equation}\label{eq:step}
  H_t-H_{t+1}=\EE\Bigl[\frac{kf_T-lf_S}{i(i-f)}\,\gamma(D)\Bigr],
\end{equation}
where the expectation is over the state $x$ after $t$ votes with the cap and over $m-1-t$ free votes.

\section{Independent voters}\label{sec:poisson}

Classical urn problems become easier if the drawings are made at the times of independent Poisson processes \cite{Holst}. We do this
for the votes before and for the votes after vote number $t+1$. For every voter $v$ let $\Pi_v$ and $\zeta_v$ be Poisson processes
with rate $1$, all of them independent, and let $\xi_v(s)=\min\{\Pi_v(s),c-1\}$ for $s\ge0$. Let $\xi(s)$ and $\zeta(r)$ be the states
with the entries $\xi_v(s)$ and $\zeta_v(r)$.

\begin{lemma}\label{lem:poisson}
\begin{enumerate}
\item[(a)] Let $x$ be a state with $x_v\le c-1$ for all $v$ and $|x|<i(c-1)$, and let $f$ be the number of voters $v$ with
$x_v=c-1$. The probability that $x$ is the state after $|x|$ votes with the cap $c$ is $(i-f)\int_0^\infty\PP(\xi(s)=x)\,ds$.
\item[(b)] Let $z$ be a state. The probability that $z$ is the state after $|z|$ free votes is
$i\int_0^\infty\PP(\zeta(r)=z)\,dr$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The process $\xi(s)$ begins with the state $0$. When it is in a state with $f<i$ full voters, each of the other $i-f$ voters
gets the next vote with rate $1$, and the full voters get none. So the next vote comes after an exponential waiting time with mean
$1/(i-f)$, and its receiver is uniformly distributed among the voters who are not full, independently of the waiting time and of
the past. Hence $\xi$ passes through the states of the rule with the cap. In every step $|\xi|$ grows by $1$. So $\xi$ visits $x$ at
most once, and it does so if and only if $x$ is the state after $|x|$ votes. It then stays in $x$ for a time with mean $1/(i-f)$.
Therefore the expected total time in $x$, which is $\int_0^\infty\PP(\xi(s)=x)\,ds$, is the probability in question divided by $i-f$.
The proof of (b) is the same, with no full voters.
\end{proof}

We insert this into \eqref{eq:step}, for the $t$ votes with the cap and for the $m-1-t$ free votes. The factors $i-f$ and $i$ cancel.
When we sum over $t$, every pair of states $x$ and $z$ with $|x|+|z|=m-1$ appears once. So \eqref{eq:telescope} becomes
\begin{equation}\label{eq:integral}
  G_c(k,l,m)-G(k,l,m)=\int_0^\infty\!\!\int_0^\infty\EE\bigl[(kf_T-lf_S)\,\gamma(D);\ |\xi(s)|+|\zeta(r)|=m-1\bigr]\,ds\,dr.
\end{equation}
Here $\EE[Z;E]$ is the mean of $Z$ times the indicator of the event $E$, the numbers $f_S$ and $f_T$ count the voters in $S$ and in
$T$ with $\xi_v(s)=c-1$, and
\[
  D=k-l+\sum_{v\in S}\bigl(\xi_v(s)+\zeta_v(r)\bigr)-\sum_{v\in T}\bigl(\xi_v(s)+\zeta_v(r)\bigr).
\]
States with $f=i$ do not occur, since then $|\xi(s)|=i(c-1)>m-1$. We shall show that the expectation in \eqref{eq:integral} is not
negative for any $s,r>0$.

\section{Full voters}\label{sec:full}

Fix $s,r>0$, and call a voter $v$ full if $\xi_v(s)=c-1$. We split the expectation in \eqref{eq:integral} according to the number $f$
of full voters. For $f=0$ the factor $kf_T-lf_S$ is $0$, and $f=i$ does not occur. So let $1\le f\le i-1$. The voters are full
independently of each other, all with the same probability $\omega$. Let $y$ be the number of full voters in $T$. Then $f_T=y$,
$f_S=f-y$ and $kf_T-lf_S=iy-lf$. For given $y$ there are $w(y)=\binom ly\binom k{f-y}$ possible sets of full voters, and $y$ runs
through the set $R$ of the integers from $\max\{0,f-k\}$ to $\min\{f,l\}$. Given the set of full voters, the numbers $1+\xi_v(s)$ for
the other voters $v$ are independent, and each of them is distributed like a variable $q$ with the values $1,\dots,c-1$ for which
$\PP(q=j)$ is proportional to $s^{j-1}/(j-1)!$. By Section~\ref{sec:lr}, $q-1$ and $q$ are log-concave.

Let $Q_n$ stand for the sum of $n$ independent copies of $q$, with $Q_0=0$, and $Z_\lambda$ for a Poisson variable with mean
$\lambda$. Different terms of a sum are always meant to be independent. We count all votes except vote number $t+1$, and also the own
votes of the voters. Then the total numbers of votes of $T$ and of $S$ are independent and are distributed like
\begin{equation}\label{eq:TS}
  T_y=cy+Q_{l-y}+Z_{lr}\qquad\text{and}\qquad S_y=c(f-y)+Q_{k-f+y}+Z_{kr}.
\end{equation}
Their sum is $N=i+m-1$ if $|\xi(s)|+|\zeta(r)|=m-1$, and $S_y-T_y=D$. So the part of the expectation in \eqref{eq:integral} that
belongs to $f$ is $\omega^f(1-\omega)^{i-f}$ times
\begin{equation}\label{eq:sum}
  \Sigma_f=\sum_{y\in R}w(y)\,(iy-lf)\,\Gamma(y),\qquad\text{where}\quad\Gamma(y)=\Gamma_N(T_y,S_y).
\end{equation}
The factor $iy-lf$ is negative for small $y$ and positive for large $y$. So we need that $\Gamma(y)$ is, roughly speaking, larger for
larger $y$.

\begin{lemma}\label{lem:compare}
Let $y,z\in R$ with $y<z$ and $y+z\le f$. Then $\Gamma(y)\le\Gamma(z)$.
\end{lemma}

\begin{proof}
Put $b=f-z$, so that $b\ge y$, and let
\[
  X=cy+Q_{l-z}+Z_{lr},\qquad Y=cb+Q_{k-f+y}+Z_{kr},\qquad U=Q_{z-y},\qquad M=c(z-y)
\]
be independent. By \eqref{eq:TS} the variables $T_y$, $S_y$, $T_z$ and $S_z$ are distributed like $X+U$, $Y+M$, $X+M$ and $Y+U$: in $T$
there are $z-y$ voters who are full for $z$ and not for $y$, and in $S$ it is the other way round. The values of $U$ are at most
$(z-y)(c-1)<M$. So by Lemma~\ref{lem:exchange} it is enough to show that $X\preceq Y$.

Let $n=(k-f+y)-(l-z)=(k-l)-(b-y)$. If $n\ge0$, then $Y$ is distributed like the sum of $X$ and an independent variable
$c(b-y)+Q_n+Z_{(k-l)r}\ge0$. Since $X$ is log-concave by Lemma~\ref{lem:lr}(b), Lemma~\ref{lem:lr}(c) gives $X\preceq Y$. If $n<0$, let
$C=cy+Q_{k-f+y}+Z_{lr}$, which is log-concave as well. Then $X$ is distributed like $C+Q_{-n}$ and $Y$ like $C+c(b-y)+Z_{(k-l)r}$. The
values of $Q_{-n}$ are at most $-n(c-1)=\bigl((b-y)-(k-l)\bigr)(c-1)\le c(b-y)$. So $Q_{-n}\preceq c(b-y)+Z_{(k-l)r}$ by
Lemma~\ref{lem:lr}(c), and $X\preceq Y$ by Lemma~\ref{lem:lr}(a).
\end{proof}

In the next lemma $\binom nj=0$ if $j<0$ or $j>n$. So $w(y)=\binom ly\binom k{f-y}$ is $0$ for all integers $y\notin R$.

\begin{lemma}\label{lem:weights}
For every integer $y$ let $W(y)=kl\binom{l-1}{y-1}\binom{k-1}{f-y}$.
\begin{enumerate}
\item[(a)] We have $w(y)\,(iy-lf)=W(y)-W(y+1)$ for all $y$, and $\sum_{y\in R}w(y)\,(iy-lf)=0$.
\item[(b)] If $a$ is an integer with $1\le a\le f/2$, then $\sum_{y=a}^{f-a}w(y)\,(iy-lf)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From $l\binom{l-1}{y-1}=y\binom ly$ and $k\binom{k-1}{f-y}=(k-f+y)\binom k{f-y}$ we get $W(y)=y(k-f+y)\,w(y)$, and from
$l\binom{l-1}y=(l-y)\binom ly$ and $k\binom{k-1}{f-y-1}=(f-y)\binom k{f-y}$ we get $W(y+1)=(l-y)(f-y)\,w(y)$. Since
$y(k-f+y)-(l-y)(f-y)=(k+l)y-lf$, this proves the first statement. We have $W(y)=0$ for $y\le0$ and for $y>l$. So the sum of
$W(y)-W(y+1)$ over all integers $y$ is $0$.

(b) By (a) the sum is
\[
  W(a)-W(f-a+1)=kl\biggl(\binom{l-1}{a-1}\binom{k-1}{f-a}-\binom{l-1}{f-a}\binom{k-1}{a-1}\biggr).
\]
If $f-a>l-1$, then the second product is $0$. Otherwise the claim is that the quotient
$\binom{k-1}n/\binom{l-1}n=\prod_{j=0}^{n-1}\frac{k-1-j}{l-1-j}$ is at least as large for $n=f-a$ as for $n=a-1$. This is true, because
$a-1<f-a\le l-1$ and all factors are larger than $1$.
\end{proof}

\section{The end of the proof}\label{sec:end}

\begin{proposition}\label{prop:positive}
We have $\Sigma_f\ge0$ for all $s,r>0$ and all $f$ with $1\le f\le i-1$.
\end{proposition}

\begin{proof}
For $y\in R$ let $\mu(y)=\min\{y,f-y\}$. We first show that $\mu(y)\in R$ and
\begin{equation}\label{eq:star}
  (iy-lf)\,\Gamma(y)\ge(iy-lf)\,\Gamma(\mu(y)).
\end{equation}
Both are clear if $y\le f/2$. Let $y>f/2$. Then $f-y<y$, and $f-y\ge\max\{0,f-k\}$ because $y\le f$ and $y\le l<k$. So
$\mu(y)=f-y\in R$, and Lemma~\ref{lem:compare} for $f-y$ and $y$ gives $\Gamma(f-y)\le\Gamma(y)$. Moreover $iy-lf>0$, because $y>f/2$ and
$i>2l$. This proves \eqref{eq:star}.

Let $y_0$ be the smallest element of $R$, and let $a_1$ be the largest value of $\mu$ on $R$. If $y_0<a\le a_1$, then $a-1$ and $a$ are
in $R$, and $(a-1)+a<f$ because $a\le f/2$. So $\Gamma(a-1)\le\Gamma(a)$ by Lemma~\ref{lem:compare}. Hence
\[
  \Gamma(\mu(y))=\Gamma(y_0)+\sum_{y_0<a\le\mu(y)}\bigl(\Gamma(a)-\Gamma(a-1)\bigr)
\]
is a constant plus a sum of nonnegative terms, and the term for $a$ occurs if and only if $a\le y\le f-a$. By \eqref{eq:star} and
Lemma~\ref{lem:weights}(a) we get
\[
  \Sigma_f\ge\sum_{y\in R}w(y)\,(iy-lf)\,\Gamma(\mu(y))
  =\sum_{a=y_0+1}^{a_1}\bigl(\Gamma(a)-\Gamma(a-1)\bigr)\sum_{y=a}^{f-a}w(y)\,(iy-lf),
\]
and the inner sums are not negative by Lemma~\ref{lem:weights}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{The inequality.} If $l=0$, then $A$ wins for certain under both rules. Let $l\ge1$. If $c=1$ or $m\ge i(c-1)$, then under capped
delegation all voters have the same number of votes in the end, and $A$ wins for certain. In all other cases the expectation in
\eqref{eq:integral} is the sum of $\omega^f(1-\omega)^{i-f}\,\Sigma_f$ over $1\le f\le i-1$, which is not negative by
Proposition~\ref{prop:positive}. So $G_c(k,l,m)\ge G(k,l,m)$.

\smallskip
\emph{Equality.} Suppose that one of the conditions in \eqref{eq:strict} is violated. If $l=0$ or $m<k-l$, then $A$ wins for certain
under both rules. If $m<c$, then no voter is full before the last vote is handed over, and both rules are the same. Now let
$2(c-1)>m+k-l$. We use the same drawings for both rules; with the cap, a full voter who is drawn is passed over. So the results can
differ only if a full voter is drawn. Let $v$ be the first one. At this time $v$ has got $c-1$ delegated votes under both rules, so in
the end the other voters have got at most $m-c+1$ of them. If $v\in T$, then $T$ has at least $l+c-1$ votes in the end and $S$ has at
most $k+m-c+1$, which is less, and $B$ wins under both rules. If $v\in S$, then $S$ has at least $k+c-1$ votes and $T$ has at most
$l+m-c+1$, which is less, and $A$ wins under both rules.

\smallskip
\emph{Strict inequality.} Suppose that all conditions in \eqref{eq:strict} hold. If $c=1$ or $m\ge i(c-1)$, then $G_c(k,l,m)=1$. But
$G(k,l,m)<1$, because it can happen that all $m$ free votes go to $T$, and then $B$ has $l+m\ge k$ votes. In all other cases it is
enough to show $\Sigma_1>0$ for all $s,r>0$. For $f=1$ we have $R=\{0,1\}$, $w(0)=k$ and $w(1)=l$, so that
$\Sigma_1=kl\,(\Gamma(1)-\Gamma(0))$. The proof of Lemma~\ref{lem:compare} for $y=0$ and $z=1$ uses $X=Q_{l-1}+Z_{lr}$,
$Y=Q_{k-1}+Z_{kr}$, $U=q$ and $M=c$. For integers $\alpha\ge\beta$ let
\[
  \delta(\alpha,\beta)=\PP(X=\beta)\,\PP(Y=\alpha)-\PP(X=\alpha)\,\PP(Y=\beta).
\]
This is not negative, since $X\preceq Y$. By the proof of Lemma~\ref{lem:exchange}, $\Gamma(1)-\Gamma(0)$ is the sum over
$u=1,\dots,c-1$ of $\PP(q=u)$ times
\begin{equation}\label{eq:delta}
\begin{aligned}
  &\delta(h-u,h-c)&&\text{if }N=2h,\\
  &\tfrac12\bigl(\delta(h+1-u,h-c)+\delta(h-u,h+1-c)\bigr)&&\text{if }N=2h+1.
\end{aligned}
\end{equation}

We claim that $\delta(\alpha,\beta)>0$ if $\alpha>\beta$, $\alpha\ge k-1$ and $\beta\ge l-1$. The variable $Y$ is distributed like
$X+V$, where $V=Q_{k-l}+Z_{(k-l)r}$ is independent of $X$. So
\[
  \delta(\alpha,\beta)=\sum_j\PP(V=j)\bigl(\PP(X=\beta)\,\PP(X=\alpha-j)-\PP(X=\alpha)\,\PP(X=\beta-j)\bigr),
\]
and no summand is negative, because $X$ is log-concave and $V\ge0$. The values of $X$ are all integers from $l-1$ on, and the values
of $V$ are all integers from $k-l$ on. So the summand for $j=\alpha-l+1$ is positive: $j$ is a value of $V$, both $\beta$ and
$\alpha-j=l-1$ are values of $X$, and $\beta-j$ is smaller than $l-1$. This proves the claim.

Now we find a positive term in \eqref{eq:delta} for $u=1$. Remember that $N=k+l+m-1$ and $c\ge2$. If $N=2h$, then $m+k-l$ is odd, so
\eqref{eq:strict} gives $m\ge k-l+1$ and $m+k-l\ge2c-1$. Hence $h\ge k$ and $h\ge c+l-1$, and $\delta(h-1,h-c)>0$ by the claim. Let
$N=2h+1$. Then $m+k-l$ is even. If $m+k-l\ge2c$, then $h\ge k-1$ and $h\ge c+l-1$, and $\delta(h,h-c)>0$ by the claim. If
$m+k-l=2c-2$, then $h=c+l-2$, and $m\ge c$ gives $k-l\le c-2$. So $c\ge3$, $h-1\ge k-1$, $h+1-c=l-1$ and $h-1>h+1-c$, and
$\delta(h-1,h+1-c)>0$ by the claim.
\end{proof}

\section{Smaller caps, and open questions}\label{sec:open}

\subsection*{Is a smaller cap always at least as good for the majority?}
Theorem~\ref{thm:main} compares a cap with no cap. It is natural to ask whether $G_c(k,l,m)$ can never increase with $c$ if $k>l$. In
Table~\ref{tab:three} this is so. By Lemma~\ref{lem:poisson}(a) we have for $m<i(c-1)$
\[
  1-G_c(k,l,m)=\int_0^\infty\EE\bigl[(i-f)\,\eta;\ |\xi(s)|=m\bigr]\,ds,
\]
where $f$ is the number of full voters and $\eta$ is $1$, $\frac12$ or $0$ if $B$ has more votes than $A$, the same number or fewer.
This is easy to compute, because the voters are independent. A numerical evaluation for all $k>l\ge1$ with $k+l\le30$, all $m\le90$
and all caps gave no counterexample, and the programs of Section~\ref{sec:programs} found none for small numbers in exact arithmetic.
We do not have a proof. The argument in Section~\ref{sec:onevote} uses that the later votes are free and do not depend on the
receivers of the earlier ones.

\subsection*{The number of delegators}
For a Poisson number of voters with mean $n$, the authors of \cite{GMS} also conjecture that $P(p,m)$ first decreases and then
increases if $m$ grows \cite[Section 6]{GMS}. For small $n$ this is not true, because it matters whether the total number of votes is
even or odd. For $n=1$ and $p=0.6$, for example, the probabilities for $m=0,1,2,3,4$ are $0.567195$, $0.565652$, $0.566060$, $0.565760$
and $0.566062$. For which $n$ and $p$ is it true?

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no other packages and run for less than a minute each. Except
for the rounded numbers in Table~\ref{tab:poisson} and in Section~\ref{sec:open} they use exact fractions. The program
\file{verify.py} knows only the rules and follows them through all possible courses. For all $k>l$ with $k+l\le8$, all $m\le10$ and all
caps it checks Theorem~\ref{thm:main}, including the condition \eqref{eq:strict}, and that $G_c(k,l,m)$ does not increase with $c$. It
also checks Corollary~\ref{cor:random} for eleven distributions $F$, Proposition~\ref{prop:simple}, and the two tables. The program
\file{second\_check.py} shares no code with the first one. It does not distinguish the voters and counts subsets instead. In this way
it checks the same statements on $G_c(k,l,m)$ for up to $9$ voters and $16$ delegated votes and for $10$ and $11$ voters and $12$
delegated votes. It also tests \eqref{eq:integral}, the lemmas and Proposition~\ref{prop:positive} for many choices of the parameters. No
computation is used in the proofs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}